\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{cite,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hyphens]{url}
\usepackage[hidelinks,hypertexnames=false,pdfauthor={Qiyuan (Alex) Gu},pdftitle={A counterexample to Graham's pebbling conjecture}]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{thm-restate}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\Crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{proposition}{Proposition}{Propositions}
\Crefname{lemma}{Lemma}{Lemmas}
\Crefname{example}{Example}{Examples}
\Crefname{question}{Question}{Questions}
\numberwithin{equation}{section}
\newcommand{\cart}{\mathbin{\square}}
\newcommand{\F}{\mathcal F}
\newcommand{\ps}{p_*}
\newcommand{\EE}{\mathbb E}
\newcommand{\de}{\delta}
\newcommand{\inter}[2]{[#1,#2]}

\title{A counterexample to Graham's pebbling conjecture}
\author{Qiyuan (Alex) Gu\thanks{University of Chicago, Chicago, IL, USA. Email: \texttt{phoenix1203@uchicago.edu}.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Graham conjectured that the pebbling number of a Cartesian product of connected graphs is at most the product of their pebbling numbers. We disprove the conjecture even when one factor is a single edge. We construct a finite connected graph $H$ of diameter $D$ with $\pi(H)=2^D$ and $\pi(K_2\cart H)>2^{D+1}$. In $H$, pebbles on different shortest paths can be brought together by a move within a distance level. We give a configuration on the product for which every solution would yield one using only shortest paths. We show that neither possible type of last move can then draw on enough initial weight to reach the target.
\end{abstract}

\section{Introduction}

The $d$-dimensional cube has $2^d$ vertices. Place $2^d$ pebbles on its vertices in any way, and prescribe a vertex $v$. Chung~\cite{Chu89} proved that one can always get a pebble to $v$ by repeatedly removing two pebbles from a vertex and placing one on a neighbour. Both the number of vertices and the diameter give sharp lower bounds here. One pebble on every vertex except $v$ allows no move, and a pile of $2^d-1$ pebbles on the vertex opposite $v$ falls one pebble short. Pebbling arose from an idea of Lagarias and Saks for a new proof of a theorem of Lemke and Kleitman~\cite{LK89} in additive number theory; see the surveys~\cite{Hur99,Hur05}.

For a connected graph $G$, the least number of pebbles that suffices for every placement and every choice of $v$ is the \emph{pebbling number} $\pi(G)$. All graphs in this paper are finite and simple. The \emph{Cartesian product} $G\cart H$ has vertex set $V(G)\times V(H)$, with two vertices adjacent if they agree in one coordinate and are adjacent in the other. Thus the cube is a product of $d$ copies of $K_2$, each of pebbling number two. Chung's result gives equality in the following conjecture, recorded as Question~3 in~\cite{Chu89}.

\begin{conjecture}[Graham]\label{conj:graham}
For all connected graphs $G$ and $H$,
\[
  \pi(G\cart H)\le \pi(G)\,\pi(H).
\]
\end{conjecture}

The conjecture holds for products of trees~\cite{Moe92}, for products of cycles~\cite{PSV95,HH98,Her03}, for products of complete bipartite graphs~\cite{FK01}, and for products of fans and of wheels~\cite{FK02}. Even for a product with $K_2$, there is a distinction between reaching a vertex and bringing two pebbles to it. Indeed, if the prescribed vertex is $(1,s)$, two pebbles at $(0,s)$ suffice, whereas one pebble there may be of no use. A graph $H$ has the \emph{$2$-pebbling property} if, from any placement on $q$ occupied vertices with more than $2\pi(H)-q$ pebbles, two pebbles can be brought to any prescribed vertex. Chung~\cite[Theorem~5]{Chu89} proved \Cref{conj:graham} for $K_m\cart H$ whenever $H$ has this property. Moews~\cite{Moe92} extended this result to $T\cart H$ for every tree $T$.

We show that the inequality can fail even for $T=K_2$.

\begin{restatable}{theorem}{mainTheorem}\label{thm:main}
There is a connected graph $H$ of diameter $D=10^{32}$ such that
\[
  \pi(H)=2^D \qquad\text{and}\qquad
  \pi(K_2\cart H)>2^{D+1}=\pi(K_2)\,\pi(H).
\]
\end{restatable}

In particular, $H$ does not have the $2$-pebbling property. The graph has fewer than $2^{4\cdot10^{29}}$ vertices. The first graph known without the $2$-pebbling property is the Lemke graph~\cite{Hur99}. Snevily and Foster~\cite{SF00} conjectured that an infinite sequence of related graphs also lacks it, and Wang~\cite{Wan01} proved this for a similar sequence. The Cartesian square of the Lemke graph has been studied as a possible counterexample to \Cref{conj:graham}~\cite{Hur05,Hur17,KSW20}.

For arbitrary connected graphs, Asplund, Hurlbert and Kenter~\cite[Theorem~3.1]{AHK18} proved the bound $\pi(G\cart H)\le 2\pi(G)\pi(H)$. Together with \Cref{thm:main} this gives $1<\beta\le 2$ for the constant in the following question.

\begin{question}
What is the least $\beta$ for which $\pi(G\cart H)\le\beta\,\pi(G)\pi(H)$ holds for all connected graphs $G$ and $H$?
\end{question}

Our example combines the two extreme placements on the cube. Almost all the pebbles lie at one vertex, and the rest occupy distinct vertices near it. A single pebble at a neighbour can replace two pebbles from the pile. The issue is which single pebbles one can use together.

Fix $x,s$ at distance $D$ in $H$. For each neighbour of $s$ we record the possible first steps of shortest $x$--$s$ paths through it. In the product we put the pile at $(0,x)$ and prescribe $(1,s)$. If every move increases distance from the pile, the last move uses either one neighbour of $s$ in copy~$1$ or two arrivals at $s$ in copy~$0$. We must therefore bound both an individual set and the union of two sets. Splitting the single pebbles between the two copies makes these bounds effective even for arbitrary moves.

In $H$ itself, suppose two neighbours $p,q$ of $x$ carry one and two pebbles, respectively. Use two pebbles from $x$ to put a second pebble on $p$. Now $p$ and $q$ can each send a pebble to a common neighbour $w$, which in turn can send one to any neighbour of $w$. If the latter is at distance two from $x$, we have saved two of the four pebbles needed from $x$ alone. Providing such a $w$ for every pair $(q,p)$ in a complete bipartite graph allows us to match vertices carrying two pebbles with vertices carrying one. The public repository \url{https://github.com/FireflySentinel/wp-open-math-problem-llm-experiment/tree/main/graham-pebbling} contains a Lean formalization of the proof and the latest version of this manuscript.

\section{Pebbling along shortest paths}\label{sec:prelim}

A \emph{configuration} $C$ on $G$ assigns a nonnegative integer $C(v)$ to each vertex $v$, and has size $|C|=\sum_v C(v)$. Write $\de_v$ for a single pebble at $v$. A \emph{pebbling move} from $v$ to a neighbour $w$ replaces $C$ by $C-2\de_v+\de_w$ provided $C(v)\ge2$. We say that $C$ \emph{reaches} $s$ if some sequence of moves, possibly empty, leaves a pebble at $s$. Sequences using disjoint groups of initial pebbles can be performed independently, even if they visit the same vertices.

For vertices $a,b$ write $d(a,b)$ for their distance and
\[
 \inter{a}{b}=\{v:d(a,v)+d(v,b)=d(a,b)\}
\]
for their \emph{interval}, the set of vertices on shortest $a$--$b$ paths. Fix $a$ and give each pebble at $v$ weight $w(v)=2^{d(a,v)}$. A move preserves total weight if it increases distance from $a$, and decreases total weight otherwise. Taking $a$ and the target at opposite ends of a diameter gives $\pi(G)\ge 2^{\operatorname{diam}G}$.

For a path $v_0\ldots v_k$, the number of pebbles one can bring to $v_k$ by moving pairs successively from $v_j$ to $v_{j+1}$ is
\begin{equation}\label{eq:path}
 \left\lfloor 2^{-k}\sum_{j=0}^k 2^j C(v_j)\right\rfloor .
\end{equation}
Indeed, after exhausting the pairs at each vertex, the pebbles left behind have total weight at most $1+2+\cdots+2^{k-1}$ in the sum with weights $2^j$. In particular, if $v\in\inter{a}{b}$, one pebble at $v$ and $w(b)-w(v)$ pebbles at $a$ suffice to reach $b$.

A move is \emph{increasing} if it goes farther from $a$. For a configuration $C$ put
\[
  W_C(v)=\sum_{u\in\inter{a}{v}\setminus\{a\}}w(u)C(u).
\]

\begin{lemma}\label{lem:increasing}
Suppose that for every ordered pair of adjacent vertices $v,u$ with $d(a,u)\le d(a,v)$ we have
\begin{equation}\label{eq:local}
  W_C(v)\le 2w(v)-w(u).
\end{equation}
If $C$ reaches $b$, then it reaches $b$ by increasing moves.
\end{lemma}

\begin{proof}
Distinguish the original pebbles. At every stage of a sequence of moves, assign to each current pebble a set of original pebbles from which it can be obtained by increasing moves alone. We keep these sets pairwise disjoint. Initially each pebble is assigned to itself. For an increasing move take the union of the sets assigned to its two inputs.

Consider any other move $v\to u$. The two sets assigned to its inputs have total weight $2w(v)$, since the moves witnessing the assignments preserve weight. Every original pebble in those sets started in $\inter{a}{v}$. Hence at least $2w(v)-W_C(v)$ of them started at $a$. By~\eqref{eq:local} we can choose $w(u)$ of these and use a shortest $a$--$u$ path to obtain the output. Assign just these pebbles to it. The assignment to the first pebble obtained at $b$ proves the lemma.
\end{proof}

For the upper bound we use a complementary observation. Several paths may end at the same vertex $b$ on the way to the target $s$, and we can use a different one for each pebble brought to $b$.

\begin{lemma}\label{lem:join}
Let $d(a,s)=D$, $b\in\inter{a}{s}$ and $d(a,b)=k$. Suppose that $C$ consists of $2^D-M$ pebbles at $a$ and $M\le 2^{D-k}$ other pebbles. For each of several disjoint nonempty groups of the other pebbles, suppose that the group together with $u_i$ pebbles at $a$ can reach some $v_i\in\inter{a}{b}$. If
\[
 \sum_i (2^{d(a,v_i)}-u_i)\ge M,
\]
then $C$ reaches $s$.
\end{lemma}

\begin{proof}
We need $2^{D-k}$ pebbles at $b$. For each group, use~\eqref{eq:path} on a shortest $a$--$b$ path through $v_i$. This gives one pebble at $b$ at a cost of $u_i+2^k-2^{d(a,v_i)}$ pebbles from $a$. There are at most $M$ groups. Obtain the remaining pebbles at $b$ using $2^k$ pebbles from $a$ apiece. The total required at $a$ is $2^D-\sum_i(2^{d(a,v_i)}-u_i)\le 2^D-M$.
\end{proof}

\section{A graph associated with a family of sets}\label{sec:graph}

Let $P,R,Z$ be disjoint nonempty sets, fix $\ps\in P$, and let $\F$ be a family of triples
\[
 g=(A,I,B),\qquad \ps\in A\subseteq P,\quad I\subseteq R,\quad B\subseteq Z .
\]
We identify $g$ with the subset $A\cup I\cup B$ of $P\cup R\cup Z$. Assume that the sets $B$ cover $Z$ and the rectangles $I\times A$ cover $R\times P$ as $g$ ranges over $\F$.

Choose integers $L\ge4$ and $D\ge 2L$. We define a graph $H=H(\F)$ with levels $0,\ldots,D$. The two extreme levels consist of single vertices $x$ and $s$, respectively. The neighbours of $x$ form level~$1$ and are precisely $P\cup R\cup Z$. Within this level we make $P\cup Z$ a clique and leave the vertices of $R$ isolated.

Between level~$1$ and $s$ there are two collections of disjoint paths, each path having one vertex in each of the indicated levels.
\begin{itemize}[leftmargin=1.6em]
\item In levels $2,\ldots,L-1$ take a path $U_v$ for each $v\in P\cup Z$ and a path $W_{qp}$ for each $(q,p)\in R\times P$. Join the first vertex of $U_v$ to $v$ and the first vertex of $W_{qp}$ to both $q$ and $p$.
\item In levels $L,\ldots,D-1$ take a path for each $g=(A,I,B)\in\F$, with first vertex $b_g$ and last vertex $t_g$. Join $t_g$ to $s$. Join $b_g$ to the last vertex of each of the paths
\begin{equation}\label{eq:incidence}
 U_v\quad(v\in A\cup B),\qquad W_{qp}\quad((q,p)\in I\times A).
\end{equation}
\end{itemize}
Finally, make each level from $2$ to $D-1$ a clique. There are no other edges. See \Cref{fig:graph} for two intersecting sets and the paths they determine.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,pt/.style={circle,fill,inner sep=1.65pt},every label/.style={font=\small},font=\small]
 \node[pt,label=left:$x$] (x) at (0,0) {};
 \node[pt,label=right:$s$] (s) at (13,0) {};
 \foreach \id/\val/\yy in {a/p_*/2,b/p/0.7,c/q/-0.7,d/z/-2}{
  \node[pt,label=above:$\val$] (\id) at (1.65,\yy) {};
  \draw (x)--(\id);
 }
 \foreach \id/\val/\yy in {A/U_{p_*}/2,B/U_p/1,C/{W_{qp}}/0,E/{W_{q p_*}}/-1,F/U_z/-2}{
  \node[pt] (\id l) at (4,\yy) {};
  \node[pt] (\id r) at (6.4,\yy) {};
  \draw[densely dashed] (\id l)--node[above] {$\val$} (\id r);
 }
 \draw (a)--(Al) (b)--(Bl) (b)--(Cl) (c)--(Cl) (d)--(Fl) (c)--(El);
 \draw[preaction={draw=white,line width=2pt}] (a)--(El);
 \foreach \id/\yy in {g/1,h/-1.25}{
  \node[pt,label=above:$b_{\id}$] (\id b) at (8.55,\yy) {};
  \node[pt,label=above:$t_{\id}$] (\id t) at (11.2,\yy) {};
  \draw[densely dashed] (\id b)--(\id t);
  \draw (\id t)--(s);
 }
 \foreach \id in {A,B,C,E} \draw (\id r)--(gb);
 \draw[preaction={draw=white,line width=2pt}] (Ar)--(hb);
 \draw (Fr)--(hb);
 \foreach \xx/\lab in {0/0,1.65/1,4/2,6.4/{L-1},8.55/L,11.2/{D-1},13/D}{
  \draw[gray] (\xx,-2.35)--++(0,-.13) node[below,black] {$\lab$};
 }
\end{tikzpicture}
\caption{Paths in $H(\F)$ for $g=(\{\ps,p\},\{q\},\varnothing)$ and $h=(\{\ps\},\varnothing,\{z\})$. The numbers below indicate levels. Dashed segments represent paths, and edges within levels are omitted. Both $W_{qp}$ and $W_{q\ps}$ lead to $b_g$.}
\label{fig:graph}
\end{figure}

Write $\ell(v)$ for the level of $v$. The covering assumptions imply that every vertex lies on an $x$--$s$ path visiting each level once. For the paths starting at $b_g$ we can always enter from $U_{\ps}$. As no edge skips a level, we have
\[
 d(x,v)=\ell(v),\qquad d(v,s)=D-\ell(v).
\]
In particular $H$ is connected and has diameter $D$. Indeed, the two walks between $v$ and $w$ via $x$ and via $s$ have lengths summing to $2D$ when we use shortest paths to the two endpoints. Every shortest path from $x$ to $b_g$ must increase the level at each step. Thus $\inter{x}{b_g}$ contains precisely the paths in~\eqref{eq:incidence} between levels $2$ and $L-1$, and meets level~$1$ in $A\cup I\cup B$. Here each $q\in I$ can use $W_{q\ps}$. The interval $\inter{x}{t_g}$ adds just the path from $b_g$ to $t_g$.

We write $N=|V(H)|$ and $Q=2^D$. Throughout we assume
\begin{equation}\label{eq:size}
 3N^2<2^{L-1}.
\end{equation}
The role of the long paths is to make this inequality possible while keeping all the incidences in~\eqref{eq:incidence}.

\begin{proposition}\label{prop:product}
Suppose $|P|+2|R|+|Z|=2r$. If for all $g=(A,I,B)$ and $g'=(A',I',B')$ in $\F$ we have
\begin{align}
 |A|+3|I|+2|B|&\le r-1,\label{eq:one}\\
 |A\cup A'|+|I\cup I'|&\le r-1,\label{eq:two}
\end{align}
then $\pi(K_2\cart H)>2Q$.
\end{proposition}

\begin{proof}
Put $2Q-2r$ pebbles at $a=(0,x)$ and one pebble at each vertex in
\[
 \bigl(\{0\}\times(P\cup R)\bigr)\ \cup\
 \bigl(\{1\}\times(R\cup Z)\bigr).
\]
Call this configuration $C$. It has size $2Q$. The weight of $(\varepsilon,v)$ with respect to $a$ is $2^{\varepsilon+\ell(v)}$. We verify \Cref{lem:increasing}. An increasing path may change copies only from $0$ to $1$, and its projection onto $H$, with repetitions suppressed, increases the level at each step.

At $(\varepsilon,x)$ the quantity $W_C$ vanishes. At a vertex over level~$1$ only pebbles over the same vertex of $H$ contribute to $W_C$. Thus $W_C\le w$ there except at $(1,q)$ for $q\in R$, where $W_C=2+4=3w/2$. There is no edge from such a vertex to another vertex of the same weight.

On a path $W_{qp}$ only pebbles over $q$ and $p$ can contribute. Their total contribution is at most $2+2=4$ in copy~$0$ and $2+2+4=8$ in copy~$1$. These bounds are at most the respective weights already at level~$2$. On $U_v$ only pebbles over $v$ can contribute. From level~$L$ onwards the total weight of all the single pebbles is at most $8r<2^L$ by~\eqref{eq:size}. Thus $W_C\le w$ whenever a move to a vertex of the same weight is possible, and $W_C\le 3w/2$ everywhere. These are precisely the bounds needed in~\eqref{eq:local}.

If $C$ reaches $(1,s)$, we may therefore use increasing moves alone. Trace the two inputs of the last move back to the initial pebbles consumed in producing them. These are disjoint sets of pebbles of combined weight $2Q$. At least $2r$ of this weight must come from the single pebbles.

If the last move is from $(1,t_g)$, the single pebbles used in copy~$0$ lie over $A\cup I$, and those in copy~$1$ over $I\cup B$. Their total weight is at most
\[
 2(|A|+|I|)+4(|I|+|B|)\le 2r-2
\]
by~\eqref{eq:one}. If the last move is from $(0,s)$, each input came from some $(0,t_g)$, possibly with different $g,g'$ for the two inputs. Only copy~$0$ can have been used. By~\eqref{eq:two} the weight of the single pebbles used is at most
\[
 2\bigl(|A\cup A'|+|I\cup I'|\bigr)\le 2r-2 .
\]
Both possibilities contradict the required weight.
\end{proof}

\section{The pebbling number of the factor}\label{sec:factor}

Only one target in $H(\F)$ requires a choice among the members of $\F$.

\begin{lemma}\label{lem:reduction}
If a configuration $C$ of size $Q$ fails to reach a vertex of $H$, that vertex is $s$. Moreover, fewer than $2^{L-1}$ pebbles of $C$ lie outside $x$, and these all lie in levels $1,\ldots,L-2$.
\end{lemma}

\begin{proof}
Let the target be at level $k$, and take a shortest path $v_0\ldots v_D$ from $x$ to $s$ through it. At each vertex off the path in level $j\ge 2$, send one pebble to $v_j$ for each pair there. At each vertex off the path in level~$1$, if $k\ge 2$, use each group of four pebbles to put one on $v_2$. This is possible by first sending two to a neighbour in level~$2$, which is either $v_2$ or adjacent to it. If $k\le 1$, send one pebble to $x$ for each pair instead. Count only the indicated outputs and the original pebbles on the path. They account for more than $Q-3N$ original pebbles, since fewer than four per vertex off the path were left ungrouped.

Let $c_j$ be the resulting counts. If the target is unreachable then $c_k=0$, and by~\eqref{eq:path} applied from the two ends,
\begin{equation}\label{eq:sides}
 \sum_{j<k} 2^j c_j< 2^k,\qquad
 \sum_{j>k} 2^{D-j} c_j< 2^{D-k}.
\end{equation}
A pebble counted at an internal vertex $v_j$ accounts for at most $\min(2^j,2^{D-j})$ original pebbles. In fact it accounts for at most two, except at $v_2$ where it may account for four. At $s$ it accounts for one. At $x$ it may account for two if $k=1$, but in this case $c_0\le 1$. For $0<k<D$, allowing for this extra pebble in the strict bounds~\eqref{eq:sides}, we account for at most
\[
 2^k+2^{D-k}\le 2^{D-1}+2<Q-3N,
\]
a contradiction.

Now let $a$ be the endpoint opposite the target. We may choose our path through any given vertex $v\ne a$. The nonempty side of~\eqref{eq:sides} counts each group with weight at least its size, and counts each original pebble at $v$ with weight $2^{d(a,v)}$. Consequently
\[
 Q-3N+(2^{d(a,v)}-1)C(v)<Q .
\]
Summing the bounds $C(v)<3N$ gives $M=\sum_{v\ne a}C(v)<3N^2<2^{L-1}$. Also $C(v)=0$ if $d(a,v)\ge L-1$.

If the target is $x$, all $M$ pebbles outside $s$ must therefore lie on the paths from $t_g$ to $b_g$. The last vertex $b$ of $U_{\ps}$ is adjacent to every $b_g$, so all these pebbles lie in $\inter{s}{b}$. Since $d(s,b)=D-L+1$, we can use \Cref{lem:join} with $a=s$, taking each of the $M$ pebbles as a separate group with $u_i=0$. This reaches $x$, a contradiction. The remaining possibility is exactly the one claimed.
\end{proof}

For the target $s$ consider the following placement outside $x$. Take disjoint $X,V\subseteq P$, a set $Y\subseteq Z$, disjoint $S,F\subseteq R$ and a set of pairs $\Gamma\subseteq (R\setminus(S\cup F))\times P$. Place one pebble at each vertex of $X\cup Y\cup S$ and two at each vertex of $F$. Place one more on each path $U_p$ with $p\in V$ and each path $W_{qp}$ with $(q,p)\in\Gamma$. The number placed is
\[
  m_0=|X|+|V|+|Y|+|S|+2|F|+|\Gamma|.
\]
Suppose these pebbles are to replace $m_0$ pebbles at $x$. For $g=(A,I,B)\in\F$ put
\begin{equation}\label{eq:weight}
\begin{aligned}
 w_g={}&2|A\cap X|+4|A\cap V|+2|B\cap Y|\\
       &+2|I\cap S|+4|I\cap F|+4|\Gamma\cap(I\times A)|\\
       &+2\min\{|X\setminus A|,|F\setminus I|\}.
\end{aligned}
\end{equation}
The first two lines give lower bounds on the savings from pebbles in $\inter{x}{b_g}$. The last line measures what we can gain by moving across level~$2$.

\begin{example}\label{ex:pair}
Let $p\in X\setminus A$ and $q\in F\setminus I$. We can use the pebble at $p$ and the pair at $q$ together as in \Cref{fig:pair}. Write $u$ for the first vertex of $U_{\ps}$, so that $u\in\inter{x}{b_g}$ for every $g$. The three pebbles together with two from $x$ reach $u$. In \Cref{lem:join} this group contributes $2^2-2=2$, even though neither $p$ nor $q$ belongs to $\inter{x}{b_g}$. Since $W_{qp}$ exists for every $(q,p)$, the most such disjoint groups we can form is the smaller of the two set sizes in~\eqref{eq:weight}.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,cell/.style={draw,circle,inner sep=0pt,minimum size=17pt},move/.style={-{Latex[length=2mm]},semithick}]
 \node[cell,label=left:$x$] (x) at (0,0) {$2$};
 \node[cell,label=above:$p$] (p) at (2.25,.9) {$1$};
 \node[cell,label=below:$q$] (q) at (2.25,-.9) {$2$};
 \node[cell,label=above:$w$] (w) at (4.5,0) {$0$};
 \node[cell,label=above:$u$] (u) at (7.5,0) {$0$};
 \draw[move] (x)--(p);
 \draw[move] (p)--(w);
 \draw[move] (q)--(w);
 \draw[move] (w)--node[below] {level $2$} (u);
\end{tikzpicture}
\caption{The numbers are initial counts and each arrow is one move. The first vertex $w$ of $W_{qp}$ receives two pebbles, enough to move one to $u$ on $U_{\ps}$.}
\label{fig:pair}
\end{figure}

\begin{proposition}\label{prop:factor}
If for every choice of $X,V,Y,S,F,\Gamma$ as above there is a $g\in\F$ with $w_g\ge m_0$, then $\pi(H)=Q$.
\end{proposition}

\begin{proof}
The diameter gives the lower bound. For the other direction suppose that a configuration fails to reach $s$ as in \Cref{lem:reduction}. Let $M$ count the pebbles outside $x$. Since $M<2^{L-1}<2^{D-L}$, we can use \Cref{lem:join} with $a=x$ and $b=b_g$ for any $g$. A group that reaches a vertex of $\inter{x}{b_g}$ at level $j$ with the aid of $u$ pebbles from $x$ \emph{saves} $2^j-u$ pebbles at $x$. We need total savings of at least $M$.

First set aside groups that save at least their size for every $g$. Two pebbles together at level $j$, $2\le j<L$, give one on $U_{\ps}$ at that level by at most one move. More generally, for two pebbles on the same path $U_v$ or $W_{qp}$ in levels $j\le k$, use $2^k-2^j$ pebbles from $x$ to bring the lower one to the other by~\eqref{eq:path}. Moving across level $k$ then saves $2^j$. The same argument works with $j=1$ if the lower pebble is at a neighbour in level~$1$ of the first vertex of the path.

Pair off pebbles on each $U_v$ and $W_{qp}$ in this way. Also set aside pairs at each $v\in P\cup Z$, which can send a pebble to $\ps$, and groups of four at each $q\in R$, which can send two pebbles to the first vertex of $W_{q\ps}$. If $v\in P\cup Z$ and both $v$ and $U_v$ still carry a pebble, set these two aside together by the argument with $j=1$. We are left with at most one pebble on each path, at most one on each $\{v\}\cup V(U_v)$, and at most three at any $q\in R$.

If a vertex $q\in R$ and some $W_{qp}$ both carry pebbles, group all the pebbles at $q$ with the one on one such path. With one pebble at $q$ the saving is two as before. With two or three, send a pair to the first vertex of $W_{qp}$ and use the argument with $j=2$. The saving of four covers the entire group, including any third pebble at $q$.

The remaining pebbles determine the sets in~\eqref{eq:weight}. Take $X$ to consist of the occupied vertices of $P$, and $V$ of those $p\in P$ with an occupied $U_p$. For $z\in Z$ include $z$ in $Y$ if there is a pebble at $z$ or on $U_z$. Take $\Gamma$ to consist of the pairs $(q,p)$ for which $W_{qp}$ is occupied. Finally let $S$ consist of the vertices of $R$ with one or three pebbles, and $F$ of those with two. These sets have the stated disjointness properties.

Choose $g$ with $w_g\ge m_0$. Each pebble at a vertex of $A\cup I\cup B$ saves two by itself, and each pebble on a path in~\eqref{eq:incidence} saves at least four. This gives the first two lines of~\eqref{eq:weight}, counting just one pebble at each vertex of $S\cap I$. For $q\in S$ with three pebbles, we can save an additional two whether or not $q\in I$. If $q\in I$, simply count the other two pebbles there as well. Otherwise use two pebbles from $x$ to obtain a fourth pebble at $q$ and proceed as for a group of four. Thus each triple at a vertex of $S$ contributes at least the two extra units omitted from $m_0$.

Use \Cref{ex:pair} for the last line of~\eqref{eq:weight}. The groups used there are disjoint from all those previously counted. Hence the savings cover all remaining pebbles and, together with the groups set aside, are at least $M$. By \Cref{lem:join} the configuration reaches $s$, a contradiction.
\end{proof}

\section{Rectangles in a bipartite graph}\label{sec:rectangles}

To estimate $|\Gamma\cap(I\times A)|$ in~\eqref{eq:weight}, we use two kinds of rectangles. With almost all columns available, we control how many new columns a set of rows requires. With only half the columns available, we allow more rows.

Let $|R|=y=10^{20}$ and $|P|=n=10^9y$. Decimal fractions stand for exact rational numbers. Consider a bipartite graph with row set $J\subseteq R$, column set $P$ and edge set $E\subseteq J\times P$. For $I\subseteq J$ and $A\subseteq P$ write
\[
 e(I,A)=|E\cap(I\times A)|,\qquad T(I)=e(I,P),\qquad K=|E|.
\]
Let $N(I)$ be the set of neighbours of $I$ in $P$ and write $z_+=\max(z,0)$.

\begin{lemma}\label{lem:rows}
Suppose each row of $J$ has degree at least two. Given $U\subseteq P$, one can choose $I\subseteq J$ of size $i\le 0.36y$ such that, writing $w=|N(I)\cap U|$, we have
\begin{equation}\label{eq:rows}
 3.99\,T(I)-3i-w-(i+w-|U|)_+\ \ge\ K-|J|.
\end{equation}
\end{lemma}

\begin{proof}
Let $\Phi(I)$ denote the left side. Since $w\le T(I)$ and $w\le |U|$, we have $\Phi(I)\ge 2.99\,T(I)-4i$. If $|J|\le 0.36y$, take $I=J$ and use $K\ge 2|J|$.

Otherwise list the rows in nonincreasing order of degree. Set aside the first $200$ rows, of total degree $K_0$. Write $l$ and $K_1$ for the number and total degree of the remaining rows. Divide these $l$ rows in order into blocks of $100$, completing the last block with rows of degree zero if necessary. In each block choose $35$ rows uniformly and independently of the choices in the other blocks. Discard the added rows and call the resulting set $I_1$. Write $i_1=|I_1|$ and $T_1=T(I_1)$.

For every outcome we have
\begin{equation}\label{eq:blocks}
 i_1\le 0.35l+35,\qquad
 T_1\ge 0.35K_1-0.175K_0 .
\end{equation}
Indeed, if the largest and smallest degrees in a block are $a$ and $b$, the chosen rows fall short of $0.35$ times the total degree in that block by at most $35(a-b)$. The sum of the differences $a-b$ is at most the largest remaining degree, which is at most $K_0/200$.

Put $w_1=|N(I_1)\cap U|$. For a column $p$ with $d$ neighbours among the $l$ rows we claim
\begin{equation}\label{eq:touch}
 \Pr\bigl(p\in N(I_1)\bigr)\le \tfrac12+0.0875d .
\end{equation} This is immediate for $d=0$ or $d\ge6$. For $1\le d\le5$, if $j$ of the neighbours are in a particular block, the probability of missing all $j$ there is
\[
 \prod_{\nu=0}^{j-1}\left(1-\frac{35}{100-\nu}\right)\ge 0.63^j .
\]
By independence the column is missed with probability at least $0.63^d$. For $d=1,\ldots,5$ we have $0.63^d\ge \tfrac12-0.0875d$, proving~\eqref{eq:touch}. Summing over $U$ gives $2\EE w_1\le |U|+0.175K_1$.

Choose an outcome with $w_1\le\EE w_1$. As $2l\le K_1$, we obtain
\[
 w_1+(i_1+w_1-|U|)_+
   =\max\{w_1,2w_1+i_1-|U|\}
   \le\max\{T_1,0.35K_1+35\}.
\]
Using~\eqref{eq:blocks} in the two alternatives yields
\begin{align*}
 \Phi(I_1)
 &\ge 0.35(2.99K_1-3l)-0.7K_0-140\\
 &\ge 1.043(K_1-l)-0.7K_0-140,
\end{align*}
where $K_1\le 2(K_1-l)$ in the last step.

Add the $200$ rows set aside at the beginning. Adding a row of degree $k$ increases $w$ by at most $k$, and the positive part in~\eqref{eq:rows} by at most $k+1$. Thus the increase in $\Phi$ is at least $1.99k-4$. For the resulting set $I$ we have $|I|\le 0.35y+235\le 0.36y$ and
\[
 \Phi(I)-(K-|J|)\ge 0.043(K_1-l)+0.29K_0-740>0 ,
\]
since $K_1-l\ge l>0.36y-200$.
\end{proof}

\begin{lemma}\label{lem:half}
If $K\ge 0.1n$, there are $I\subseteq J$ and $A_0\subseteq P$ with $|I|\le 0.63y$ and $|A_0|\le 0.499n$ such that
\[
 4e(I,A_0)-|A_0|\ge K+3y .
\]
\end{lemma}

\begin{proof}
For $K\le 1.4n$, take the $0.63y$ rows of largest degree, or all rows if there are fewer. These rows contain at least $0.63K$ edges. Take $A_0$ to be their set of neighbours, truncated to size $0.499n$ if necessary. Then $e(I,A_0)\ge |A_0|$ and
\[
 4e(I,A_0)-|A_0|\ge 3\min\{0.63K,0.499n\}\ge K+3y .
\]

For $K>1.4n$, choose the columns first. Take the $0.499n$ columns of largest degree as $A_0$, and write $T=e(J,A_0)$. Choosing up to $0.63y$ rows with the most neighbours in $A_0$ gives $e(I,A_0)\ge 0.63T$. If every selected column has degree at least two, then $|A_0|\le T/2$ and $T\ge 0.499K$ by averaging. Hence
\[
 4e(I,A_0)-|A_0|\ge 2.02T\ge 2.02\cdot0.499K>K+3y .
\]
Otherwise each omitted column has degree at most one, so $T\ge K-0.501n$. In this case $2.52T-0.499n\ge 2.52(K-0.501n)-0.499n>K+3y$.
\end{proof}

\section{The counterexample to Graham's conjecture}\label{sec:counterexample}

Keep $n=10^9y$ and $y=10^{20}$ as in \Cref{sec:rectangles}, and take
\[
 |P|=n,\qquad |R|=y,\qquad |Z|=n-40,\qquad r=n+y-20.
\]
In particular $|P|+2|R|+|Z|=2r$. Fix $\ps\in P$. We want the sets $A\cup I$ to have pairwise unions of size less than $r$. We allow a set with nearly all the columns of $P$ to use at most $0.36y$ rows of $R$. A set with fewer than half the columns may use more rows, since the union of two such column sets still misses part of $P$.

More precisely, put $c_1=0.36y$ and $c_2=0.64y-21$. We call $(A,I)$ \emph{admissible} if $\ps\in A\subseteq P$, $I\subseteq R$ and, writing $a=|A|$ and $i=|I|$, at least one of the following holds.
\begin{enumerate}[label=\textup{(\Roman*)},leftmargin=3em]
 \item $i\le c_1$ and $a+i\le n-10$.
 \item $2a\le n-21$ and at least one of $i\le c_2$ and $a+i\le y-10$ holds.
\end{enumerate}
Let $\F$ consist of all triples $(A,I,B)$ with $(A,I)$ admissible and $B\subseteq Z$ satisfying
\begin{equation}\label{eq:budget}
 a+3i+2|B|\le r-1 .
\end{equation}
Every admissible pair has $a+3i\le r-1$, by $n-10+2c_1\le r-1$ in (I) and $n/2+3y\le r-1$ in (II).

\begin{lemma}\label{lem:unions}
The family $\F$ satisfies the covering assumptions of \Cref{sec:graph} and the two inequalities of \Cref{prop:product}.
\end{lemma}

\begin{proof}
The triples $(\{\ps,p\},\{q\},\{z\})$ belong to $\F$ for every $p\in P$, $q\in R$ and $z\in Z$. This gives the coverings. Inequality~\eqref{eq:one} is~\eqref{eq:budget}. For~\eqref{eq:two}, two pairs of type~\textup{(I)} give at most $n+2c_1\le r-1$, and two of type~\textup{(II)} give at most $n-21+y=r-1$. If the pairs have different types, let the second be of type~\textup{(II)}. If its row set has size at most $c_2$, the bound is $n+c_1+c_2=r-1$. Otherwise the two sums $a+i$ are at most $n-10$ and $y-10$, respectively. Since both column sets contain $\ps$, the left side of~\eqref{eq:two} is at most $(n-10)+(y-10)-1=r-1$.
\end{proof}

It remains to prove that some member of the family gives the savings in \Cref{prop:factor}. Fix $X,V,Y,S,F,\Gamma$ as in that proposition. If $|X|,|V|<10^4 y$ and $|Y|<2y$, take $B=Y$ and
\[
 A=X\cup V\cup\{\ps\}\cup A_0 ,
\]
where $A_0$ and $I$ are independent uniform subsets of $P$ and $R$ of sizes $0.499n$ and $0.63y$, respectively. We have $a\le 0.499n+2\cdot10^4y+1$, so \textup{(II)} and~\eqref{eq:budget} hold. In~\eqref{eq:weight} every member of $S$ contributes $2\cdot0.63$ in expectation, every member of $F$ contributes $4\cdot0.63$, and each pair of $\Gamma$ contributes at least $4\cdot0.63\cdot0.499>1$. Thus $\EE w_g\ge m_0$ and some triple suffices.

For the other choices we use a bipartite graph as in \Cref{sec:rectangles}. Let $J$ be the set of rows containing at least two pairs of $\Gamma$, and take $E=\Gamma\cap(J\times P)$. Write
\[
  l=|J|,\qquad K=|E|,\qquad \sigma=K-l,\qquad U=P\setminus(X\cup V).
\]
Thus $\sigma\ge l$, $K\le 2\sigma$ and $|F|\le y-l$. The rows outside $J\cup F$ contribute at most one each to $|S|+|\Gamma|$. It follows that
\begin{equation}\label{eq:demand}
 m_0\le |X|+|V|+|Y|+y+|F|+\sigma .
\end{equation}

For an admissible pair with $I\subseteq J\cup F$ denote by
\[
 \Delta(A,I)=\bigl|\,|X\setminus A|-|F\setminus I|\,\bigr|
\]
the number of elements left unmatched in \Cref{ex:pair}. In the following formulas we write $e(I,A)$ for $e(I\cap J,A)$ when $I$ also contains rows of $F$.

\begin{lemma}\label{lem:criterion}
Suppose that $|Y|\ge 2y$ or $a\ge 2y$. An admissible pair $(A,I)$ with $I\subseteq J\cup F$ extends to a triple $g\in\F$ with $w_g\ge m_0$ if
\begin{equation}\label{eq:criterion}
 4e(I,A)-3|I\cap J|+2|V|+18
 \ \ge\ \sigma+|A\cap U|+3|V\setminus A|+\Delta(A,I).
\end{equation}
\end{lemma}

\begin{proof}
Take $B\subseteq Y$ as large as~\eqref{eq:budget} permits. Then
\[
 2|B|-|Y|\ge y+18-a-3i.
\]
Indeed, if $B=Y$ this follows from the hypothesis. Otherwise $2|B|\ge r-2-a-3i$ and $|Y|\le n-40$. Substitute this estimate and~\eqref{eq:demand} in $w_g-m_0$. Using $a=|A\cap X|+|A\cap V|+|A\cap U|$, the terms involving $X$ and $F$ reduce to
\[
 -|X\setminus A|-|F\setminus I|+2\min\{|X\setminus A|,|F\setminus I|\}
 =-\Delta(A,I).
\]
The terms involving $V$ give $2|V|-3|V\setminus A|$. Thus $w_g-m_0$ is at least the left side of~\eqref{eq:criterion} minus its right side.
\end{proof}

\begin{lemma}\label{lem:wide}
If $\max\{|X|,|V|\}\ge 10^4y$, a pair of type~\textup{(I)} satisfies the hypotheses of \Cref{lem:criterion}.
\end{lemma}

\begin{proof}
Apply \Cref{lem:rows} to $U$ and write $i=|I|$, $T=T(I)$ and $w=|N(I)\cap U|$. Begin with
\[
 A_1=X\cup V\cup N(I)\cup\{\ps\}.
\]
At most $w+1$ of its columns belong to $U$. To obtain $a+i\le n-10$ we must delete at least
\[
 d=(|A_1|+i+10-n)_+\le (i+w-|U|)_++11
\]
columns. In particular $d\le i+10\le y$ since $|A_1|\le n$.

If $|X|\ge 10^4y$, delete $\max\{d,|F|\}$ columns of $X\setminus\{\ps\}$. Then $\Delta(A,I)\le d$ and $V\subseteq A$. Otherwise delete $d$ columns of $V\setminus\{\ps\}$. Now $\Delta(A,I)=|F|$, but $3d+|F|\le 2|V|$. In both cases
\[
 3|V\setminus A|+\Delta(A,I)\le 2|V|+d .
\]
Choose the columns to delete with the fewest neighbours in $I$. At most $y$ are deleted from at least $10^4y-1$ candidates, so
\[
 4e(I,A)\ge 4T\left(1-\frac{y}{10^4y-1}\right)\ge 3.99T .
\]
We still have $a\ge 10^4y-y>2y$. The difference between the two sides of~\eqref{eq:criterion} is at least
\[
  3.99T-3i+18-\sigma-(w+1)-d
  \ \ge\ 3.99T-3i-w-(i+w-|U|)_+-\sigma+6 ,
\]
which is positive by \Cref{lem:rows}.
\end{proof}

\begin{lemma}\label{lem:narrow}
If $|X|,|V|<10^4y$ and $|Y|\ge 2y$, a pair of type~\textup{(II)} satisfies the hypotheses of \Cref{lem:criterion}.
\end{lemma}

\begin{proof}
Here we can always include $V$ and $\ps$. We may add all of $X$ and up to $0.499n$ other columns and still have $2a\le n-21$.

If $K\ge 0.1n$, take $I,A_0$ from \Cref{lem:half} and put $A=X\cup V\cup\{\ps\}\cup A_0$. We have $i\le 0.63y\le c_2$, $|A\cap U|\le |A_0|+1$ and $\Delta(A,I)=|F|$. Since $3i+|F|<3y$, the bound $4e(I,A)-|A_0|\ge K+3y$ gives~\eqref{eq:criterion}.

Suppose now that $K<0.1n$. For any choice of rows $I_0\subseteq J$ we can include all their neighbours. Choose $A$ between $V\cup N(I_0)\cup\{\ps\}$ and $V\cup N(I_0)\cup\{\ps\}\cup X$, and let $I=I_0\cup I_F$ with $I_F\subseteq F$. Then $e(I,A)=T(I_0)$ and $|A\cap U|\le T(I_0)+1$. Thus it suffices to arrange
\begin{equation}\label{eq:imbalance}
 \Delta(A,I)\le 3\bigl(T(I_0)-|I_0|\bigr)-\sigma+2|V|+17 .
\end{equation}

If $l\ge c_2$, take the $c_2$ rows of $J$ of highest degree for $I_0$, let $I_F=\varnothing$ and include all of $X$. Averaging the degrees minus one gives
\[
 3\bigl(T(I_0)-c_2\bigr)-\sigma
 \ge (3c_2-l)\frac{\sigma}{l}\ge y-l\ge |F|=\Delta(A,I).
\]
This proves~\eqref{eq:imbalance}.

If $l<c_2$, take $I_0=J$. Start with $A=V\cup N(J)\cup\{\ps\}$ and $I=J$. If $|X\setminus A|\ge |F|$, add just enough columns of $X$ to make the two sizes equal. This gives $\Delta(A,I)=0$. Otherwise leave $A$ unchanged and add rows of $F$ until the two sizes match or the maximum permitted row count $\max\{c_2,y-10-a\}$ is reached. Since $a\le |V|+K+1$ and $|F|\le y-l$, we obtain
\[
 \Delta(A,I)\le \bigl(|F|+l-(y-10-a)\bigr)_+
 \le 10+a\le 11+|V|+2\sigma .
\]
This suffices for~\eqref{eq:imbalance}, whose right side is now $2\sigma+2|V|+17$.
\end{proof}

\mainTheorem*
\begin{proof}
Take $H=H(\F)$ for the family just constructed, with $L=100n$ and $D=10L$. The graph is connected of diameter $D$ by \Cref{lem:unions} and the description in \Cref{sec:graph}. Since $|\F|\le 2^{3n}$,
\[
 N\le 2+3n+L(2n+ny)+D\,2^{3n}<2^{4n},
 \qquad 3N^2<2^{L-1}.
\]
By \Cref{lem:unions} and \Cref{prop:product} we have $\pi(K_2\cart H)>2^{D+1}$. For the factor, the averaging argument following \Cref{lem:unions} gives $w_g\ge m_0$ for some $g$ when $|X|,|V|<10^4y$ and $|Y|<2y$. In every other case this follows from \Cref{lem:criterion,lem:wide,lem:narrow}. Hence \Cref{prop:factor} gives $\pi(H)=2^D$. Since $\pi(K_2)=2$, the result follows.
\end{proof}

\subsection*{AI Declaration}
The construction and proof were discovered by OpenAI's GPT-6.3 Astra under the substantial direction of the author. The manuscript and the Lean formalization were written by Anthropic's Claude Opus~5.5. The author takes full responsibility for the content.

\begingroup
\small
\bibliographystyle{alpha}
\bibliography{graham_pebbling_counterexample}

@article{Chu89,
  author  = {Chung, Fan R. K.},
  title   = {Pebbling in hypercubes},
  journal = {SIAM Journal on Discrete Mathematics},
  volume  = {2},
  number  = {4},
  pages   = {467--472},
  year    = {1989},
  doi     = {10.1137/0402041}
}

@article{Moe92,
  author  = {Moews, David},
  title   = {Pebbling graphs},
  journal = {Journal of Combinatorial Theory, Series B},
  volume  = {55},
  number  = {2},
  pages   = {244--252},
  year    = {1992},
  doi     = {10.1016/0095-8956(92)90043-W}
}

@article{Her03,
  author  = {Herscovici, David S.},
  title   = {Graham's pebbling conjecture on products of cycles},
  journal = {Journal of Graph Theory},
  volume  = {42},
  number  = {2},
  pages   = {141--154},
  year    = {2003},
  doi     = {10.1002/jgt.10080}
}

@article{AHK18,
  author  = {Asplund, John and Hurlbert, Glenn and Kenter, Franklin},
  title   = {Pebbling on graph products and other binary graph constructions},
  journal = {Australasian Journal of Combinatorics},
  volume  = {71},
  number  = {2},
  pages   = {246--260},
  year    = {2018}
}

@article{LK89,
  author  = {Lemke, Paul and Kleitman, Daniel},
  title   = {An addition theorem on the integers modulo $n$},
  journal = {Journal of Number Theory},
  volume  = {31},
  number  = {3},
  pages   = {335--345},
  year    = {1989},
  doi     = {10.1016/0022-314X(89)90077-2}
}

@article{Hur99,
  author  = {Hurlbert, Glenn H.},
  title   = {A survey of graph pebbling},
  journal = {Congressus Numerantium},
  volume  = {139},
  pages   = {41--64},
  year    = {1999}
}

@article{Hur05,
  author  = {Hurlbert, Glenn},
  title   = {Recent progress in graph pebbling},
  journal = {Graph Theory Notes of New York},
  volume  = {49},
  pages   = {25--37},
  year    = {2005}
}

@article{PSV95,
  author  = {Pachter, Lior and Snevily, Hunter S. and Voxman, Bill},
  title   = {On pebbling graphs},
  journal = {Congressus Numerantium},
  volume  = {107},
  pages   = {65--80},
  year    = {1995}
}

@article{HH98,
  author  = {Herscovici, David S. and Higgins, Aparna W.},
  title   = {The pebbling number of {$C_5\times C_5$}},
  journal = {Discrete Mathematics},
  volume  = {187},
  number  = {1--3},
  pages   = {123--135},
  year    = {1998},
  doi     = {10.1016/S0012-365X(97)00229-X}
}

@article{FK01,
  author  = {Feng, Rongquan and Kim, Ju Young},
  title   = {Graham's pebbling conjecture on product of complete bipartite graphs},
  journal = {Science in China Series A: Mathematics},
  volume  = {44},
  number  = {7},
  pages   = {817--822},
  year    = {2001},
  doi     = {10.1007/BF02880130}
}

@article{FK02,
  author  = {Feng, Rongquan and Kim, Ju Young},
  title   = {Pebbling numbers of some graphs},
  journal = {Science in China Series A: Mathematics},
  volume  = {45},
  number  = {4},
  pages   = {470--478},
  year    = {2002},
  doi     = {10.1007/BF02872335}
}

@article{SF00,
  author  = {Snevily, Hunter S. and Foster, James A.},
  title   = {The 2-pebbling property and a conjecture of {G}raham's},
  journal = {Graphs and Combinatorics},
  volume  = {16},
  number  = {2},
  pages   = {231--244},
  year    = {2000},
  doi     = {10.1007/PL00021179}
}

@article{Wan01,
  author  = {Wang, Stephen S.},
  title   = {Pebbling and {G}raham's conjecture},
  journal = {Discrete Mathematics},
  volume  = {226},
  number  = {1--3},
  pages   = {431--438},
  year    = {2001},
  doi     = {10.1016/S0012-365X(00)00177-1}
}

@article{Hur17,
  author  = {Hurlbert, Glenn},
  title   = {The weight function lemma for graph pebbling},
  journal = {Journal of Combinatorial Optimization},
  volume  = {34},
  number  = {2},
  pages   = {343--361},
  year    = {2017},
  doi     = {10.1007/s10878-016-9993-z}
}

@article{KSW20,
  author  = {Kenter, Franklin and Skipper, Daphne and Wilson, Dan},
  title   = {Computing bounds on product graph pebbling numbers},
  journal = {Theoretical Computer Science},
  volume  = {803},
  pages   = {160--177},
  year    = {2020},
  doi     = {10.1016/j.tcs.2019.09.050}
}
\endgroup
\end{document}